\documentclass[11pt]{article}
\usepackage[margin=25mm,a4paper]{geometry}

\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools,graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\bits}[1]{\mathtt{#1}}

\newcommand{\draftnotes}{\paragraph{Generative AI disclosure.} The human investigator initiated and directed the research. OpenAI ChatGPT assisted with exploratory computation, mathematical derivation, code generation, literature searching, editing and manuscript preparation. Generative AI is not listed as an author.}
\author{T. daesaka}
\date{}

\title{A Universal Finite Two-Ant Cycle on Euclidean and Hyperbolic Regular Tilings}
\hypersetup{pdftitle={A Universal Finite Two-Ant Cycle on Euclidean and Hyperbolic Regular Tilings},pdfauthor={T. daesaka}}
\begin{document}
\maketitle
\begin{abstract}
Two Langton ants with identical turn-and-flip rules share an initially white regular tiling $\{p,q\}$ of the Euclidean or hyperbolic plane. We exhibit adjacent initial placements related by a half-turn and prove that the complete labelled system returns to its initial state after exactly $4q$ synchronous rounds. The two read words coincide and have the explicit form $0^q101^q0^{q-1}1^{q-1}$, with a maximum of $2q$ black cells. The total number of distinct visited cells is $4q-8$ for triangular tilings and $4q-6$ otherwise. The ants never occupy the same cell at a round boundary, and the same orbit is obtained by either fixed sequential update order under the stated read-flip-move convention. Exact algebraic and affine-coordinate computations confirm the construction in 36 hyperbolic tilings and all three Euclidean regular tilings. The construction illustrates how local cooperative recolouring produces finite recurrent motion in unbounded spaces.
\end{abstract}
\par\medskip
\section{Introduction}
Interacting virtual ants have long been studied, including periodic cooperative behaviour observed by Beuret and Tomassini \cite{beuret}. Here we give an explicit short recurrence on the infinite Euclidean and hyperbolic regular tilings, with a period depending only on the number $q$ of polygons at a vertex. This is an existence construction for a particular initial placement, not a classification of all two-ant states or a claim that periodic multi-ant behaviour is new. In particular, \cite[Section~3]{beuret} reports periodic cooperative motion, including effects of the updating order and periodic boundary conditions. The result below differs by giving a fixed finite-support recurrence on infinite regular tessellations and proving its period and footprint for every allowed $(p,q)$.

\section{Model and initial geometry}
Let $\{p,q\}$ denote the regular face-to-face tessellation by regular geodesic $p$-gons, with $q$ incident at every vertex, $p,q\ge3$ and $(p-2)(q-2)\ge4$. Both labelled ants have the \emph{same} chirality, read the bit on the current cell, turn one side to the right on white and one to the left on black, flip the current colour, and move. They share a single board. A synchronous round reads both current cells before flipping and moving. We consider only the configurations below, where source cells are distinct; no rule for multiple reads of a single cell is needed. Sequential updates read, flip and move one ant at a time, with no occupancy exclusion for movement.

Let $r$ be one face-side rotation about the initial centre $o$, and $h$ the half-turn about the midpoint of a reference side. The white and black frame updates are
\[
a=rh,\qquad b=r^{-1}h,\qquad a^q=b^q=\Id .
\]
Their fixed points are vertices of the tiling. Put $F=r^{-1}hr$, the half-turn about the midpoint of another side of the initial polygon. Let ant A have frame $\Id$, and ant B have frame $F$. Their initial cells are adjacent. Both frames and the entire white colouring are exchanged by $F$.

\begin{lemma}[Symmetry and no simultaneous overlap]
At the beginning of every synchronous round, the ants have frames $g$ and $Fg$, and the board is $F$-invariant. The two read bits agree and the two source cells are distinct.
\end{lemma}
\begin{proof}
The initial condition has the property. The half-turn $F$ has only its centre (a side midpoint) as a fixed point in the plane, never a tile centre. Thus $go\ne Fgo$. An invariant board assigns equal colours to these distinct centres. Both update by the same right multiplication, and flipping the exchanged pair preserves invariance. Induction proves the claim.
\end{proof}
In either sequential order, the first ant only flips its own source, distinct from the other's source. Thus the two flips and frame updates agree with synchronous evolution. Movement is allowed through an occupied arrival cell; this does not alter the colour read at the second source.

\section{Universal cycle}
\begin{theorem}\label{thm:cycle}
The two ants each read the word
\[
S=\bits{0}^q\bits{10}\bits{1}^q\bits{0}^{q-1}\bits{1}^{q-1}.
\]
The minimal complete labelled-state period is $4q$ rounds, and the largest number of black cells is $2q$. This holds for every regular Euclidean or hyperbolic tiling in the stated domain.
\end{theorem}
\begin{proof}
Let $v$ be the vertex fixed by $a$. We first establish that its star and the star of $Fv$ contain disjoint sets of polygons. A polygon containing both vertices would, by geodesic convexity, contain the midpoint of the segment $[v,Fv]$. This midpoint is the fixed point of $F$, in the interior of a side of the two initial polygons. Only those two polygons contain it. The vertices $v,Fv$ lie in opposite open half-planes of that side, so neither polygon contains both. This proves disjointness. The first $q$ white moves consequently process the two disjoint stars and return the ants to their initial frames, with $2q$ black cells.

The following black move clears the initial pair and exchanges their cells, since $bo=Fo$. The next white move reblackens those two cells. Ant A's frame is now $ba=Fh$. Using $hb h=a^{-1}$ and $ho=a^{-1}o$, the positions of its next $q$ black reads are
\[
ba b^j o=F a^{-j-1}o,\qquad 0\le j<q.
\]
This is exactly the reverse order of the other initial star. Symmetry gives the corresponding reverse traversal for ant B. Both stars are black when this phase starts, so the $q$ black reads are legal and erase the board.

Since $b^q=\Id$, ant A remains in the frame $ba$ at this point. Its next white star has vertex
\[
C=ba v=r^{-2}v,
\qquad D=FC=r^{-1}v
\]
for ant B, using $hv=r^{-1}v$. These are the endpoints of the side whose midpoint is fixed by $F$. The two stars meet in precisely the two polygons sharing that side, by the face-to-face property. In the proposed $q-1$ white moves A omits the last star polygon $ba a^{q-1}o=bo=Fo$, and B omits $o$. Thus the sets of tiles read by the two ants in this phase are disjoint. They start from a white board; the prescribed white reads are legal and leave $2q-2$ black cells. The terminal frames are $b$ and $Fb$.

For $0\le j<q-1$, the positions of the final black reads of A satisfy
\[
b^{j+1}o=F ba a^{q-2-j}o.
\]
Indeed $Fb=r^{-1}$, $r^{-1}a^{-1}r=b$ and $ro=o$. These are the other ant's just-blackened cells in reverse order, so the final phase clears the board, and the frames return to $\Id,F$ because $b^q=\Id$.

The total length is $q+2+q+(q-1)+(q-1)=4q$. The black count after each phase is $2q,2q-2,2q,0,2q-2,0$, and it is strictly monotone within each constant-colour phase. The only intermediate all-white state occurs at $2q+2$, with A's frame $ba=Fh\ne\Id$. Hence there is no earlier complete labelled-state recurrence. The maximal black count follows from the same phase counts.
\end{proof}

\begin{table}[!htbp]
\centering
\begin{tabular}{clrr}
\toprule
Phase&Common read word&Rounds elapsed&Black cells at end\\\midrule
1&$0^q$&$q$&$2q$\\
2&$1$&$q+1$&$2q-2$\\
3&$0$&$q+2$&$2q$\\
4&$1^q$&$2q+2$&0\\
5&$0^{q-1}$&$3q+1$&$2q-2$\\
6&$1^{q-1}$&$4q$&0\\\bottomrule
\end{tabular}
\caption{The exact six-phase cycle. Both ants use identical rules; each phase length is counted in rounds, not individual ant updates.}
\end{table}

\begin{corollary}[Exact footprint]\label{cor:footprint}
The number of different cells read by either ant during a complete cycle is
\[
N=
\begin{cases}
4q-8,&p=3,\\
4q-6,&p\ge4.
\end{cases}
\]
\end{corollary}
\begin{proof}
For a vertex $x$, let $\mathcal S(x)$ be its incident cell set, and let $O,O'=FO$ be the two initial cells. In the proof of Theorem~\ref{thm:cycle}, all cells read in the first four phases constitute
$A=\mathcal S(v)\cup\mathcal S(Fv)$, with $|A|=2q$ and disjoint stars. The last two phases use
\[
B=(\mathcal S(C)\setminus\{O'\})\cup
  (\mathcal S(D)\setminus\{O\}),
\]
with $|B|=2q-2$ and disjoint summands. The vertices $C,D,v$ belong to $O$, with $v$ adjacent to $D$; $v$ is adjacent to $C$ exactly if $p=3$. In a face-to-face tessellation, two distinct vertices of a face are contained in exactly two faces if they form an edge of that face, and exactly one otherwise. This follows because any second shared face must meet the first in a common edge containing both vertices. Thus the cells of $\mathcal S(v)$ belonging to $B$ are $O$, the other face across $vD$, and, if $p=3$, the other face across $vC$. These latter faces are distinct from each other and from $O'$ (which does not contain $v$). The half-turn gives the same count for the disjoint star at $Fv$. Hence $|A\cap B|=4$ if $p\ge4$, and $6$ otherwise. Since $|A\cup B|=4q-2-|A\cap B|$, the formula follows.
\end{proof}

\section{Exact computation and examples}
On a regular hyperbolic tiling we represent the triangle reflection group by matrices over the real algebraic-integer subring generated by $2+2\cos(2\pi/\operatorname{lcm}(p,q))$. The two angle coefficients $2+2\cos(2\pi/p)$ and $2+2\cos(2\pi/q)$ are obtained by a Chebyshev recurrence. Coefficients are reduced modulo the minimal polynomial and cell equality is tested by coefficient-vector equality. For Euclidean tilings an exact affine representation over the quadratic integer ring generated by a $p$-th root of unity suffices.

The archived exhaustive \emph{parameter-grid} check covered all 28 hyperbolic pairs $3\le p,q\le8$ with $(p-2)(q-2)>4$, and all three Euclidean pairs. This is not exhaustive over initial ant placements; the initial frames are those of the theorem. Each case checks every prescribed read, distinct source centres, board erasure, and absence of earlier complete labelled-state return. The exact footprint formula is also checked in the revision verifier, which additionally tests eight hyperbolic pairs outside the original grid, for a total of 39 tilings.

\begin{table}[!htbp]
\centering
\begin{tabular}{lrrrr}
\toprule
Geometry&$(p,q)$&Period&Visited cells&Max. black\\\midrule
Euclidean&$(3,6)$&24&16&12\\
Euclidean&$(4,4)$&16&10&8\\
Euclidean&$(6,3)$&12&6&6\\
Hyperbolic&$(3,7)$&28&20&14\\
Hyperbolic&$(4,5)$&20&14&10\\
Hyperbolic&$(4,8)$&32&26&16\\
Hyperbolic&$(7,3)$&12&6&6\\\bottomrule
\end{tabular}
\caption{Representative exact computations. The visited-cell counts agree with Corollary~\ref{cor:footprint}.}
\end{table}

\section{Extensions and limitations}
The construction differs from a toroidal recurrence relying on a trail wrapping around a finite domain: all visited cells lie in a finite patch of the infinite plane. The result applies to two ants only in the specified initial frames; it is not a classification of cooperative highways. The same local proof suggests cycles of length $2(u+w)$ in nonregular meshes where the first two disjoint stars have valence $u$, the second pair has valence $w$, and the required reverse-path identities and no-overlap conditions are satisfied. Merely specifying the two valences does not prove these geometric conditions on an arbitrary mesh. Spherical tilings are excluded from the universal statement because the half-turn and intersection geometry need separate treatment. Simulations on the five regular spherical solids yield periods $8,16,12,20,12$ for $(3,3),(3,4),(4,3),(3,5),(5,3)$ respectively; these are not used in the proof.

Because the orbit is supported on a finite patch, altering structure outside that patch while preserving its transitions does not change the entire cycle. Thus even infinite observation of the cooperative read words need not identify the global space. The formula $4q$ is an explicit valence-dependent result, but the 1997 cooperative-oscillation experiments \cite{beuret} provide important antecedents; we make no claim of priority for periodic motion in general.

\paragraph{Reproducibility.} The supplementary files accepted by Hexagon are included in the ancillary directory; the complete working archive also includes source and data formats not supported by Hexagon.  The archive provides \texttt{regular\_two.py}, \texttt{euclidean\_two.py}, their dependencies, \texttt{review\_footprint.py}, and CSV outputs. All tests use a fully white initial board and the same update rule for both ants.\draftnotes

\end{document}